\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{iteris}
\NewDocumentCommand \Iteris {m} { \__iteris_math:nnn {#1}{}{} }
\NewDocumentCommand \IterisDecimal {mm} { \__iteris_math:nnn {#1}{#2}{} }
\NewDocumentCommand \IterisPeriodic {mmm} { \__iteris_math:nnn {#1}{#2}{#3} }
\usepackage{needspace}
\usepackage{xurl}
\usepackage[hidelinks]{hyperref}

\newtheorem{theorem}{Theorem}
\newtheorem{proposition}{Proposition}
\newtheorem{corollary}{Corollary}
\newcommand{\Ham}{d_{\mathrm H}}
\newcommand{\ord}{\operatorname{ord}}
\newcommand{\ceil}[1]{\left\lceil #1 \right\rceil}

\title{Rational Numerals and Carry Geometry in Iteris}
\author{Patricio M. Vera\\
  \normalsize\href{mailto:patricio@simbionte.org}{\texttt{patricio@simbionte.org}}}
\date{25 November 2026}

\begin{document}
\maketitle

\begin{abstract}
Iteris is a positional notation in base \(10^4\). It writes each
four-digit decimal block as a Cistercian-inspired glyph and arranges
the glyphs in a horizontal row. We specify a canonical representation
of every rational number and determine the lengths of its fractional
prefix and repeating block cycle. The graph of legal single-stroke
edits in a quadrant is an isometric subgraph of a five-dimensional
binary cube.
The Cartesian product of these quadrant graphs makes node distances
additive. We derive the exact distribution of decimal carry costs
on words of \(m\) decimal digits, including leading zeros as needed
to fill the width. Stroke parity rules out a one-stroke ordering of
all \(10^m\) words. A construction attains the minimum total edit
cost \(10^m+2^m-2\) for an open order. For the four positions of one
node the open minimum is \(10{,}014\) and numerical order costs
\(19{,}986\).
\end{abstract}

\section{Introduction}

Cistercian numerals combine several decimal digits around a common stem.
The historical forms varied in their orientation, stroke shapes, and
placement of decimal positions. Documented uses include foliation,
indexes, and dates \cite{king,miller}. Historical sources also describe
extensions beyond \(9{,}999\), and the modern \texttt{xistercian}
package already renders Cistercian numerals in \LaTeX{} \cite{miller,spratte}.
Iteris adopts one vertical convention \cite{weisstein} and places its
glyphs in a positional sequence extending in both directions from the
radix point.

We first describe how place value, the four quadrants, and the
horizontal row work together. We then ask how to write a rational
whose decimal repeat starts inside a four-digit group. The same set of
glyphs defines a graph by single-stroke edits. We use it to measure the
cost of an increment and to find the least costly order in which to
visit all glyphs of a given width.

\section{The Iteris notation}

\subsection{Base and place value}

Iteris groups decimal digits in fours. Each group is one digit of the
positional system in base
\[
  B=10^4=10{,}000.
\]
We call the glyph for a base-\(B\) digit a \emph{node}. Write
\(D=\{0,\ldots,B-1\}\). A \emph{well-formed Iteris numeral} is a
tuple \(w=(s,\mathbf a,\mathbf b,\mathbf e)\), where
\[
  s\in\{-1,+1\},\qquad
  \mathbf a=(a_k,\ldots,a_0)\in D^+,\qquad
  \mathbf b=(b_1,\ldots,b_t)\in D^*,\qquad
  \mathbf e=(e_1,\ldots,e_\ell)\in D^* .
\]
Here \(D^+\) consists of nonempty finite words, and \(D^*\) also
includes the empty word. The words store, in reading order, the
integer blocks, the fractional prefix, and the repeating blocks.
A minus sign is drawn exactly when \(s=-1\). The radix point
appears exactly when \(t+\ell>0\), followed by \(\mathbf b\)
and then \(\mathbf e\). An overbar appears exactly when \(\ell>0\)
and spans \(\mathbf e\). A numeral with empty \(\mathbf e\)
is terminating and has decoded value
\begin{equation}
  x=s\left(\sum_{i=0}^{k} a_i B^i+\sum_{j=1}^{t} b_j B^{-j}\right),
  \qquad a_i,b_j\in\{0,\ldots,9999\}.
  \label{eq:finite}
\end{equation}
The radix point marks the boundary. The last integer node has weight
\(B^0\), and the first fractional node has weight \(B^{-1}\). To
convert a terminating decimal, group its integer and fractional digits
in fours starting at the radix point and moving outward. Pad the
outer ends of incomplete groups with zeros. For example,
the blocks \(\mathtt{0001}\;\mathtt{0000}\;\mathtt{0005}\) represent
\(1\cdot B^2+0\cdot B+5=100{,}000{,}005\), and the fractional block
\(\mathtt{0700}\) contributes \(700/B=0.07\).

\subsection{The node and its four quadrants}

A node's four quadrants encode, in order of increasing place value, units
(upper right), tens (upper left), hundreds (lower right), and thousands
(lower left). A stem is always drawn. Each quadrant contains a subset
of five available segments. In the units quadrant, \(p_1\) and \(p_2\)
are the upper and lower horizontal segments, \(p_3\) joins the upper
stem point to the lower outer point, \(p_4\) joins the lower stem
point to the upper outer point, and \(p_6\) joins the outer points.
Reflections in the stem and in the horizontal midline generate the
other quadrants. Table~\ref{tab:strokes} gives the common stroke table.
The five primitive labels follow the digits formed by single segments.
Digit \(5\) combines \(p_1\) and \(p_4\). An all-zero node consists of
the stem alone.

\begin{table}[htbp]
\centering
\begin{tabular}{c@{\qquad}l@{\qquad\qquad}c@{\qquad}l}
\hline
Digit & Stroke set & Digit & Stroke set\\
\hline
\(0\) & \(\varnothing\)         & \(5\) & \(\{p_1,p_4\}\)\\
\(1\) & \(\{p_1\}\)             & \(6\) & \(\{p_6\}\)\\
\(2\) & \(\{p_2\}\)             & \(7\) & \(\{p_1,p_6\}\)\\
\(3\) & \(\{p_3\}\)             & \(8\) & \(\{p_2,p_6\}\)\\
\(4\) & \(\{p_4\}\)             & \(9\) & \(\{p_1,p_2,p_6\}\)\\
\hline
\end{tabular}
\caption{The stroke set for each digit in the adopted convention.
The common stem does not enter the stroke set.}
\label{tab:strokes}
\end{table}

\subsection{Horizontal reading order}

Each stem stays vertical within its node. The nodes occupy separate
slots on a single line, read left to right. The row begins with a minus
sign if needed, followed by the integer nodes from most to least
significant. A radix point introduces the fractional nodes, and a
continuous overbar marks exactly the nodes that repeat. This layout
lets a multi-node numeral occupy the same position in a formula as
a conventional numeral. Arithmetic operators, grouping symbols,
and exponents retain their usual roles. For example,
\(2^{10000}\) can be written \(\Iteris{2}^{\Iteris{10000}}\), with
the entire two-node exponent reduced to superscript size.

\begin{figure}[htbp]
\centering
\[
\begin{array}{r@{\qquad}l@{\qquad}l}
\text{Value} & \text{Blocks in reading order} & \text{Iteris numeral}\\
\hline
9{,}999 & \mathtt{9999} & \Iteris{9999}\\[3pt]
10{,}000 & \mathtt{0001}\;\mathtt{0000} & \Iteris{10000}\\[3pt]
100{,}000{,}005.07 &
  \mathtt{0001}\;\mathtt{0000}\;\mathtt{0005}\;.\;\mathtt{0700}
  & \IterisDecimal{100000005}{0700}
\end{array}
\]
\caption{Crossing \(9999\) requires a second, more significant node. A
zero inside a numeral occupies a full slot and retains its stem.
In the last row the radix point separates three integer nodes from
one fractional node.}
\label{fig:horizontal}
\end{figure}

The reference layout sets the quadrant width to \(W=H/5\), where
\(H\) is the stem height. Adjacent node centers are \(3W\) apart.
The radix point occupies a separate slot of width \(W\). The bar
extends from one quadrant width before the first repeating stem to
one quadrant width after the last. Figure~\ref{fig:horizontal}
illustrates the node boundaries and how a bare stem carries place value.
The full horizontal geometry is specified in Iteris Core \cite{iteris}.

\subsection{Recurring fractions}

Write \(A=\sum_{i=0}^{k} a_i B^i\) for the value of the integer word.
If \(\ell>0\), put \(C=\sum_{i=1}^{\ell} e_i B^{\ell-i}\).
The decoded value is
\begin{equation}
  V(w)=s\left(A+\sum_{j=1}^t b_j B^{-j}
                 +\frac{C}{B^t(B^\ell-1)}\right).
  \label{eq:decode}
\end{equation}
When \(\ell=0\), omit the last term, giving \eqref{eq:finite}.
The period length \(\ell\) counts every block under the bar,
including initial zeros. Well-formed numerals can decode to the
same value. For example, a zero integer block followed by a
repeating \(9999\) block decodes to one.

\section{The canonical rational expansion}
\label{sec:canonical}

Block division specializes the classical theory of rational radix
expansions to \(B=10^4\) \cite[Chapter~IX]{hardywright}.
The prefix and period formulas below are the corresponding
radix-\(B\) formulas. The Iteris specification determines how to
display this expansion as a canonical sequence of nodes, with the
overbar aligned to node boundaries.

Given \(x\in\mathbb Q\), write \(|x|=p/q\) in lowest terms with
\(p\ge0\), \(q>0\). The block division rule \(N(x)\) sets
\(s=-1\) exactly when \(x<0\). It writes
\(A=\lfloor p/q\rfloor\) in base \(B\) with no leading zero
unless the integer word is \((0)\). Starting at \(r_0=p\bmod q\),
emit \(b_{j+1}\) at step \(j+1\) by Euclidean division
\[
   Br_j=q b_{j+1}+r_{j+1},\qquad 0\le r_{j+1}<q.
\]
Stop at the first zero remainder or first repeated nonzero
remainder. At a zero remainder the fractional word consists of
all blocks emitted so far and the cycle is empty. When \(r_{t+\ell}\)
is the first repeated remainder and \(r_t\) is its earlier
occurrence, the first \(t\) emitted blocks form the prefix and the
next \(\ell\) blocks form the cycle. Each remainder lies in
\(\{0,\ldots,q-1\}\), so the rule stops after finitely many steps.

For the division rule, extending the output by zero blocks after
termination or by repetition in the recurring case gives an
infinite word \(d_1d_2\cdots\). With the corresponding continuation
of remainders, Euclidean division gives, for every \(j\ge0\),
\[
  \frac{p}{q}=A+\sum_{i=1}^j d_iB^{-i}+\frac{r_j}{qB^j},
  \qquad 0\le r_j<q .
\]
The bound on \(r_j\) proves \(V(N(x))=x\) by taking the limit,
using the geometric series in \eqref{eq:decode}. The same
argument beginning at step \(j\) gives the value of the remaining
fractional tail as \(r_j/q\) at its own scale.

A well-formed numeral \(w\) is \emph{canonical} when it satisfies
the following conditions on its sign and block words.
\begin{enumerate}
  \item The integer sequence begins with a nonzero block or consists
        of one block. The sign is positive when every block in the
        three words is zero.
  \item With no bar, the fractional prefix is empty or ends in a
        nonzero block.
  \item With a bar, the cycle is primitive, meaning it is not a
        repetition of a shorter word.
  \item With a bar, the cycle is neither the singleton \(\mathtt{0000}\)
        nor the singleton \(\mathtt{9999}\).
  \item With a bar and a nonempty prefix, \(b_t\ne e_\ell\).
\end{enumerate}
\begin{proposition}[Canonical form and block division]
\label{prop:syntax}
A well-formed numeral \(w\) is canonical if and only if
\(w=N(V(w))\).
\end{proposition}

\begin{proof}
First suppose \(w=N(V(w))\). The rule gives condition (1).
If it terminates after emitting a block, that block is nonzero
because at the final step \(Br_{t-1}=qb_t\) and \(r_{t-1}>0\).
This gives condition (2). If it repeats, the value of the
fractional tail after each position \(j\) is \(r_j/q\).
A cycle that is a proper power of a shorter word of length
\(h<\ell\) would give equal tails after \(t\) and \(t+h\), hence
an earlier repeated remainder. A singleton cycle of \(0000\) or \(9999\)
would give \(r_t/q=0\) or \(1\), respectively, so both are
excluded. If \(t>0\) and \(b_t=e_\ell\), the cycle could start one
block earlier with a right rotation. Then the equal tails after
\(t-1\) and \(t+\ell-1\) would also give an earlier repeat.
This proves conditions (3)--(5).

Conversely, suppose conditions (1)--(5) hold. Extend the fractional
blocks by zeros or by indefinite repetition of the cycle.
Conditions (3) and (4) exclude tails of all \(B-1\) blocks, so each
tail has value in \([0,1)\). Thus \(A=\lfloor |V(w)|\rfloor\),
and successive multiplication of the tails by \(B\) followed by
taking the floor recovers the displayed blocks. This is the
digit-selection step of division. The sign and integer word
match by (1). In the terminating case, (2) fixes the first zero
remainder, including the empty fractional word when \(t=0\).
No nonzero remainder repeats before step \(t\): equal remainders
\(r_i=r_j\) with \(i<j<t\) would give equal tails after \(i\)
and \(j\), so the tail after \(i\) would be periodic and nonzero,
contradicting termination.

In the recurring case, (3) and (4) exclude eventual zeros.
Primitivity gives least period \(\ell\), and any eventual period
\(h\) is a multiple of \(\ell\). Otherwise a shift by \(h\)
would give a repeated word of length \(\gcd(h,\ell)<\ell\).
If the repeat started before \(t\), the blocks at positions \(t\)
and \(t+h\) would agree, since both would lie inside the
periodic tail. The block at \(t+h\) is \(e_\ell\), which violates
(5). Since the tails determine their remainders and vice versa,
division must return the displayed prefix and cycle. Hence
\(w=N(V(w))\).
\end{proof}

The tests use only the displayed blocks. The check for primitivity
can be done in linear time by computing the prefix function of the
cycle word, which gives the length of its longest proper prefix
that is also a suffix. The cycle is a proper power exactly when
the candidate period given by subtracting that length is smaller
than the word length and divides it.

\needspace{14\baselineskip}
\begin{theorem}[Existence, uniqueness, and lengths]
\label{thm:rational}
Every rational number has a unique canonical Iteris numeral. Write its
reduced denominator as \(q=2^a5^bM\), with \(\gcd(M,10)=1\), and set
\[
   t=\ceil{\frac{\max(a,b)}{4}}.
\]
If \(M=1\), there are exactly \(t\) fractional blocks and no period.
If \(M>1\), there are exactly \(t\) fractional blocks before the bar and
the period has length
\[
   \ell=\ord_M(B)=\frac{\ord_M(10)}{\gcd(\ord_M(10),4)}
\]
in blocks, where \(\ord_M\) denotes multiplicative order modulo \(M\).
\end{theorem}

\begin{proof}
By Proposition~\ref{prop:syntax},
the normalized block conditions characterize the well-formed
numerals \(w\) satisfying \(w=N(V(w))\). The identity \(V(N(x))=x\)
then shows that \(N(x)\) is canonical and that every canonical
numeral of value \(x\) equals \(N(x)\).

The division rule gives \(r_j\equiv pB^j\pmod q\).
When \(M=1\), the first zero occurs at the least \(j\) for which
\(q\mid B^j\), since \(\gcd(p,q)=1\). This gives \(j=t\).
When \(M>1\), no zero remainder occurs. Equality of remainders
\(r_j=r_{j+h}\) for \(h\ge 1\) is equivalent to
\[
    q\mid B^j(B^h-1).
\]
Since \(B^h-1\) is coprime to \(10\), this is equivalent to
\(j\ge t\) and \(\ord_M(B)\mid h\). If \(L=\ord_M(10)\), then
\(B^h\equiv1\pmod M\) is equivalent to \(L\mid 4h\), giving the
stated length. Any block expansion with a prefix of length \(j\)
and a cycle of length \(h\) has a reduced denominator dividing
\(B^j(B^h-1)\) by \eqref{eq:decode}, so these lengths are minimal.
\end{proof}

For \(1/7\), the ordinary period has six digits. The Iteris period
contains three blocks, or twelve digits, so the bar ends on a
block boundary. The \(1/30000\) example illustrates how a zero block
before the bar retains its place value.
\[
\begin{array}{r@{\qquad}l@{\qquad}l}
\text{Value} & \text{Fractional blocks} & \text{Iteris numeral}\\
\hline
 1/6      & \mathtt{1666}\;\overline{\mathtt{6666}}
          & \IterisPeriodic{0}{1666}{6666}\\[4pt]
 1/7      & \overline{\mathtt{1428}\;\mathtt{5714}\;\mathtt{2857}}
          & \IterisPeriodic{0}{}{1428,5714,2857}\\[4pt]
 1/30000  & \mathtt{0000}\;\overline{\mathtt{3333}}
          & \IterisPeriodic{0}{0000}{3333}\\[4pt]
 -3.14159 & \mathtt{1415}\;\mathtt{9000}
          & -\IterisDecimal{3}{1415,9000}
\end{array}
\]

\begin{corollary}[Block period lengths]
\label{cor:cycles}
Assume \(M>1\) in Theorem~\ref{thm:rational} and put
\(L=\ord_M(10)\). One block cycle spans
\(4\ell=\operatorname{lcm}(4,L)\) decimal digits. It occupies one
node exactly when \(M\mid 9999\), and at most two nodes exactly
when \(M\mid 10^8-1\). For a prime \(p\nmid 10\), the block period
of \(1/p\), measured in base-\(B\) blocks, divides
\((p-1)/\gcd(p-1,4)<p-1\). Relative to the least decimal period
\(L=\ord_p(10)\), the block count is \(L/\gcd(L,4)\).
In particular, the two counts are equal when \(L\) is odd.
\end{corollary}

\begin{proof}
The length relation follows from Theorem~\ref{thm:rational}.
The one- and two-node criteria are \(B\equiv 1\pmod M\) and
\(B^2\equiv 1\pmod M\), respectively. For the prime claim,
put \(d=\gcd(p-1,4)\). Then \(B^{(p-1)/d}\) is a power of
\(10^{p-1}\equiv 1\pmod p\). Since \(p\) is odd, \(d\ge 2\).
\end{proof}

For \(1/101\), the period \(\mathtt{0099}\) fits in one node.
For \(1/17\), \(10\) has order \(16\) modulo \(17\), since
\(10^8\equiv-1\pmod{17}\). The cycle spans sixteen decimal
digits grouped into four nodes.
\[
  \frac{1}{17}
   = 0.\overline{\mathtt{0588}\,\mathtt{2352}\,\mathtt{9411}\,\mathtt{7647}}
   = \IterisPeriodic{0}{}{0588,2352,9411,7647}
\]

\section{The graph of valid digit edits}
\label{sec:edit-graph}

Let \(S(d)\) be the stroke set of digit \(d\).
Represent \(S(d)\) by its incidence vector on \((p_1,p_2,p_3,p_4,p_6)\).
The ten vectors are vertices of the binary cube \(Q_5\).
Let \(G\) be the graph induced on these vertices. Isometric
subgraphs of hypercubes were characterized by Djokovi\'c
\cite{djokovic}. We give a direct isometry proof for this
particular graph. Its edges
join valid digits that differ by exactly one added or deleted
stroke. A move along an edge therefore always ends at a valid
digit. Figure~\ref{fig:graph} gives all thirteen edges.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[
  x=1cm,y=0.92cm,
  digit/.style={circle,draw,fill=white,minimum size=6mm,inner sep=1pt},
  edge/.style={draw=black!70,semithick}
]
  \foreach \level in {0,...,3}{
    \draw[black!10] (-0.3,-\level) -- (5.7,-\level);
    \node[anchor=west,font=\small] at (5.85,-\level) {\level};
  }
  \node[anchor=west,font=\small] at (5.85,0.55) {Strokes};
  \coordinate (d0) at (2.7,0);
  \coordinate (d4) at (0,-1);
  \coordinate (d1) at (1.35,-1);
  \coordinate (d6) at (2.7,-1);
  \coordinate (d2) at (4.05,-1);
  \coordinate (d3) at (5.4,-1);
  \coordinate (d5) at (0.675,-2);
  \coordinate (d7) at (2.025,-2);
  \coordinate (d8) at (3.375,-2);
  \coordinate (d9) at (2.7,-3);
  \foreach \a/\b in {0/1,0/2,0/3,0/4,0/6,1/5,1/7,2/8,4/5,6/7,6/8,7/9,8/9}{
    \draw[edge] (d\a) -- (d\b);
  }
  \foreach \d in {0,...,9}{
    \node[digit] at (d\d) {\(\d\)};
  }
\end{tikzpicture}
\caption{The graph \(G\) of one-stroke edits in one quadrant. Vertices
are placed by the number of active strokes. The stem is excluded.}
\label{fig:graph}
\end{figure}

\begin{theorem}[Stroke edits and Hamming distance]
\label{thm:isometric}
For any two digits \(d,e\), the shortest path length in \(G\) is
\[
   d_G(d,e)=\Ham(S(d),S(e))=\lvert S(d)\mathbin{\triangle}S(e)\rvert.
\]
The diameter of \(G\) is \(4\). The node graph, in which one move
edits a single stroke and preserves a valid node, is the fourfold
Cartesian product \(G^{\square 4}\). It has \(10^4\) vertices,
\(52{,}000\) edges, and diameter \(16\).
\end{theorem}

\begin{proof}
Every edge changes one stroke, so Hamming distance is a lower bound.
For a family of stroke sets closed under taking subsets, this bound
is attained by deleting strokes down to the intersection of the two
sets and then adding strokes up to the second set.

Our family comprises all subsets of \(S(3),S(5),S(9)\) except
\(F=\{p_1,p_2\}\). The intersection of two valid sets is valid:
only \(S(9)\) among them contains \(F\), and its intersection
with itself is \(S(9)\). A deletion path from any set other than
\(S(9)\) stays valid. When deleting from \(S(9)\) to a proper
valid subset, that subset omits \(p_1\) or \(p_2\), so delete one
of those omitted strokes first. The rest of the deletions stay
valid. Applying this to both sets and reversing the second path
shows that the intersection construction works here as well.

Only digit \(9\) has three strokes. Its distance can reach \(4\)
only with a disjoint singleton, giving pairs \(\{3,9\}\) and
\(\{4,9\}\). Each two-stroke set intersects \(S(9)\), and the
only disjoint two-stroke pair is \(\{5,8\}\). The other pairs
have distance at most \(3\). Thus the diameter is \(4\).

A node move changes exactly one quadrant, giving the Cartesian
product. Projecting a path to each quadrant gives a lower bound
equal to the sum of quadrant distances. Following a shortest path
in each quadrant in turn attains the sum. Each choice of a varying
quadrant and three fixed digits contributes \(13\) edges, giving
\(4\cdot10^3\cdot13\) edges. Four pairs of quadrants each at
distance \(4\) attain the product diameter.
\end{proof}

Downward closure guarantees cube isometry, and this table exhibits
isometry with downward closure broken by the missing set \(F\).

\section{The geometry of decimal carry}

Here \(m\) counts decimal positions. The vertices of
\(G^{\square m}\) are words of exactly \(m\) decimal digits, padded
with zeros on the left when needed. The padding fixes which
positions contribute to the edit cost. Canonicity in
Section~\ref{sec:canonical} applies to the displayed sequence of
base-\(B\) nodes. In particular, for \(m=4\) the whole word labels
one node and its leading zero digits occupy quadrants within that
node.

The following two jumps share a destination and show how numeric
and stroke distances differ.
\[
\begin{array}{c@{\qquad}c@{\qquad}r@{\qquad}r}
 \text{Decimal transition} & \text{Iteris transition} &
     \text{Numeric increase} & \text{Stroke edits}\\
 \hline
 \mathtt{0000}\to\mathtt{1000} & \Iteris{0}\to\Iteris{1000} & 1000 & 1\\[3pt]
 \mathtt{0999}\to\mathtt{1000} & \Iteris{999}\to\Iteris{1000} & 1 & 10
\end{array}
\]
The carry in the second jump clears three strokes from each of three
quadrants and adds one stroke in the thousands quadrant.

In the usual radix-addition algorithm, incrementing a decimal
integer propagates a carry through its trailing run of nines
\cite[Section~4.3.1]{knuth2}. Here the cost of the increment is the
graph distance between the stroke patterns of the two fixed-width
words. The following theorem gives the exact distribution of that
cost.

\begin{theorem}[Carry cost]
\label{thm:carry}
Let \(n\) be a nonnegative integer written in \(m\) decimal
positions, padded on the left with zeros, and suppose
\(n<10^m-1\). Use one copy of \(G\) per position and let
\(\Delta_m(n)\) be the shortest graph distance between \(n\) and
\(n+1\) in that product. If \(n\) ends in \(k\) nines and \(a<9\)
is the digit immediately preceding them, then
\[
  \Delta_m(n)=3k+c_a,\qquad
  (c_0,\ldots,c_8)=(1,2,2,2,1,3,1,2,1).
\]
For each \(k=0,\ldots,m-1\), the costs \(3k+1,3k+2,3k+3\)
occur \(4\cdot10^{m-k-1}\), \(4\cdot10^{m-k-1}\), and
\(10^{m-k-1}\) times, respectively.
\end{theorem}

\begin{proof}
The increment replaces the last \(k\) nines by zeros, increments
the preceding digit \(a\), and preserves the rest. By
Theorem~\ref{thm:isometric} and the same product distance argument
for \(m\) positions, the total is the sum of those edits.
The \(9\to0\) distance is \(3\). Reading the two stroke sets for
\(a\) and \(a+1\) in Table~\ref{tab:strokes} gives \(c_a\).
Among the nine possibilities for \(a\), four have \(c_a=1\),
four have \(c_a=2\), and one has \(c_a=3\). Each choice leaves
\(m-k-1\) unrestricted digits, giving the counts.
\end{proof}

For one node, \(m=4\). The theorem counts all \(9{,}999\) successor
steps within a node. Since \(c_5=3\) and all other \(c_a\) are
smaller, the cost \(12\) occurs only for \(5999\to6000\).
The transition \(9999\to10000\) changes the number of nodes and
lies outside this fixed-width calculation.

\begin{corollary}[Total cost, mean, and variance]
\label{cor:cost}
For \(m\ge 1\), the total cost of counting from \(0\) to
\(10^m-1\) is
\[
  \sum_{n=0}^{10^m-2}\Delta_m(n)=2(10^m-1)-3m .
\]
For a uniformly chosen increment among those \(10^m-1\) steps,
\[
\begin{aligned}
  \mathbb E[\Delta_m] &= 2-\frac{3m}{10^m-1},\\
  \operatorname{Var}(\Delta_m) &= \frac{14}{9}
                          -\frac{9m^2 10^m}{(10^m-1)^2}.
\end{aligned}
\]
The mean tends to \(2\) and the variance to \(14/9\).
\end{corollary}

\begin{proof}
The digit tour \(0\to1\to\cdots\to9\to0\) costs \(18\).
Position \(i\), with \(i=0\) for the units place, goes through
this tour \(10^{m-i-1}\) times with the final \(9\to0\) omitted.
Its contribution is \(18\cdot10^{m-i-1}-3\). Summing over
\(i=0,\ldots,m-1\) gives the total. Dividing by \(10^m-1\) gives
the mean.

Theorem~\ref{thm:carry} makes the digit \(a\) preceding the
trailing nines uniform on \(\{0,\ldots,8\}\) and independent of
the count \(K\) of trailing nines. Thus \(c_a\) takes values
\(1,2,3\) with probabilities \(4/9,4/9,1/9\), respectively,
and has variance \(4/9\). The law of \(K\) is proportional to
\(r^k\) for \(0\le k<m\), with \(r=1/10\).
For \(Z(r)=\sum_{k=0}^{m-1}r^k\),
\(r\,d(\log Z)/dr=\mathbb E[K]\), and applying \(r\,d/dr\) again
gives \(\operatorname{Var}(K)\). Using \(Z(r)=(1-r^m)/(1-r)\)
gives
\[
  \mathbb E[K]=\frac{r}{1-r}-\frac{m r^m}{1-r^m}
  =\frac19-\frac{m}{10^m-1},
\]
so that \(\mathbb E[\Delta_m]=3\,\mathbb E[K]+5/3\) agrees with the
mean above, and
\[
  \operatorname{Var}(K)
  =\frac{10}{81}-\frac{m^2 10^m}{(10^m-1)^2}.
\]
Independence gives
\(\operatorname{Var}(\Delta_m)=9\operatorname{Var}(K)+4/9\).
\end{proof}

\section{Optimal stroke orderings}
\label{sec:optimal-order}

A combinatorial Gray code lists objects with a prescribed small
change between consecutive entries \cite{savage,mutze}. Here a
one-stroke code would visit every fixed-width word once along a
Hamiltonian path in the edit graph. We charge graph distance between
consecutive
listed words, including the return to the first word for a
cyclic order. An edit path between two listed words can pass
through another valid word without visiting that word in the order.

\begin{theorem}[Optimal open and cyclic orders]
\label{thm:gray}
For \(m\ge 1\), the even and odd stroke-parity classes in
\(G^{\square m}\) have respective sizes
\((10^m+(-2)^m)/2\) and \((10^m-(-2)^m)/2\).
The even class is larger for even \(m\), and the odd class is
larger for odd \(m\). The graph
has no one-stroke Gray code visiting all \(10^m\) words. The
minimum total stroke distance is \(10^m+2^m-2\) for an open
order and \(10^m+2^m\) for a cyclic order. Both minima are
attained by orders with steps of one or two strokes.
\end{theorem}

\begin{proof}
A single stroke flips parity. The even digit class is
\(\{0,5,7,8\}\), and the remaining six digits are odd. The
difference between the numbers of even and odd words is the
product of the signed parity sums of the coordinates, namely
\((4-6)^m=(-2)^m\), with absolute difference \(2^m\).

Let \(A>B\) denote the sizes of the majority and minority classes.
In an open order, the minority vertices separate the majority
vertices into at most \(B+1\) runs. At least \(A-B-1=2^m-1\)
consecutive pairs therefore have both words in the majority
class, so each of those pairs costs at least two strokes.
Each other step costs at least one stroke. This gives the
open bound and rules out a one-stroke order. The same argument
gives at most \(B\) majority runs in a cyclic order, so at least
\(2^m\) of its steps cost at least two strokes.

For a matching construction, use the one-stroke path
\[
  P=(1,5,4,0,2,8,9,7,6).
\]
It visits every digit except \(3\), which is at distance two
from both endpoints. Partition the words into groups indexed
by the set \(T\) of positions with digit \(3\). The free
coordinates in each group are copies of \(P\).

Within each group, we use a reflected ordering of the free
coordinates, as in the standard generation of tuples
\cite[Section~7.2.1.1]{knuth4a}.

Each such grid has a one-stroke traversal from the corner with
all free digits \(1\) to the corner with all free digits \(6\).
For no free coordinates the traversal visits only one word.
Otherwise, inductively traverse the nine slices of the first
free coordinate in path order, alternating between the traversal
of the remaining coordinates and its reverse. Consecutive slices
meet at the same corner in those coordinates, because by induction
the traversal of the remaining coordinates ends at their all-\(6\)
corner and its reverse starts there. Since \(P\) has nine vertices,
an odd number, the traversal ends at the all-\(6\) corner.

List the groups in binary reflected Gray order of the masks for
\(T\), starting with \(T=\varnothing\). The order is obtained
recursively by prefixing \(0\) to the previous list and \(1\) to
its reversal. Consecutive masks, including the closing pair,
differ in one bit.
Index the groups by \(r=0,\ldots,2^m-1\) in this Gray order.
Traverse even-indexed groups from the all-\(1\) corner of their
free coordinates to the all-\(6\) corner, and odd-indexed groups
in reverse. For the singleton group \(T=\{1,\ldots,m\}\), both
corner descriptions denote the same word \((3,\ldots,3)\).

At a join from an even index to an odd index, the outgoing and
incoming corners both use \(6\) on their free coordinates. At a
join from an odd index to an even index, both use \(1\). The
closing join is of the latter kind because \(2^m\) is even.
The masks differ in exactly one coordinate, where a \(3\) is
exchanged with the corresponding endpoint digit. This costs two
strokes since \(d_G(3,1)=d_G(3,6)=2\). At either join incident to
the singleton, there are no common free coordinates to match,
so the same cost calculation applies.

The open order has \(10^m-2^m\) internal steps of cost one and
\(2^m-1\) joins of cost two. The cyclic order adds the closing
join of cost two. These costs attain the respective lower bounds.
\end{proof}

For one node the optimal open order uses \(9{,}984\) steps of
cost one and \(15\) of cost two, a total of \(10{,}014\).
The optimal cyclic order costs \(10{,}016\). Numerical order
uses \(19{,}986\) strokes from \(0000\) through \(9999\).

\paragraph{Reassigning the glyphs to decimal digits.}
Keeping the bare stem at zero, the same ten stroke sets admit
\(9!\) assignments to the digits. By Theorem~\ref{thm:gray} with
\(m=1\), the minimum closed digit tour cost is \(12\). The
adopted assignment costs \(18\). Of the \(362{,}880\) assignments,
\(18{,}192\), or about \(5.01\%\), cost less than \(18\).
To reproduce the count, enumerate permutations \(\pi\) of the
digits with \(\pi_0=0\) and sum the ten distances
\(\lvert S(\pi_i)\mathbin{\triangle}S(\pi_{(i+1)\bmod 10})\rvert\)
from Table~\ref{tab:strokes}. The two orientations are counted
separately. The tour cost \(T\) governs the counting cost only to
leading order. By the argument of Corollary~\ref{cor:cost}, position
\(i\) contributes \(T\cdot10^{m-i-1}-d_G(\pi_9,\pi_0)\), so the
exact total also depends on the closing distance.

\section{Discussion and reproducibility}

The arithmetic distance and the stroke distance answer different
questions about the same numerals. A large change in value may
alter one stroke, and the cost of a unit increment depends on
which digits carry. The graph makes this behavior explicit for
the adopted set of shapes. For a different stroke table, the
isometry and local costs can be tested again.

The project repository contains the core specification, a
reference SVG, and a browser demonstration with exact examples
of recurring decimals \cite{iteris}. At the cited revision, the
\texttt{paper/} directory contains \texttt{check\_iteris\_paper.py}
for Sections~\ref{sec:edit-graph}--\ref{sec:optimal-order}
and \texttt{iteris.sty} for the worked examples.
The script uses the Python standard library and checks the digit
graph, the carry and traversal results for widths \(1\) through
\(4\), and all \(9!\) assignments with zero fixed. Run it with
\texttt{python paper/check\_iteris\_paper.py} from the repository
root. The companion script \texttt{paper/iteris\_extra\_checks.py}
checks Section~\ref{sec:canonical}, verifying Theorem~\ref{thm:rational}
for every denominator \(q<4000\) and the canonical-form conditions
by enumeration in small bases. The results in this
paper cover exact positional representation and a discrete edit
metric. How readily people learn or transcribe the glyphs, and how
robustly software reads them from images, are questions for
separate evaluations.

\paragraph{AI assistance.}
The author used AI tools in preparing this work.
Gemini 4 Neon was used to explore the notation and its graph
interpretation, and it proposed the limiting variance calculation.
Claude (Fable 5.2 and Opus 5.5) was used to check the first draft
independently; Claude Fable 5.2 proposed the syntactic
characterization and the optimal stroke ordering, and Claude Opus 5.5
commented on publication venues and on the Deep Review report. Grok Bot was used to review the second draft, and it
suggested clarifications to the definitions, parity classes, and
period bounds. ChatGPT 6.2 Sol Ultra was used for proof checks,
drafting, and \LaTeX{} preparation. The author takes full
responsibility for all content.


\begin{thebibliography}{99}
\bibitem{king}
David A. King.
\emph{The Ciphers of the Monks: A Forgotten Number-Notation of the
Middle Ages}.
Boethius 44. Franz Steiner Verlag, Stuttgart, 2001.

\bibitem{miller}
Kirk Miller.
Background for Unicode consideration of Cistercian numerals.
Unicode Technical Committee document L2/20-290, 10 December 2020.
\url{https://www.unicode.org/L2/L2020/20290-cistercian-digits.pdf}.

\bibitem{spratte}
Jonathan P. Spratte.
\texttt{xistercian} Cistercian numerals in \LaTeX, version 1.3, 2025.
\url{https://ctan.org/pkg/xistercian}.

\bibitem{weisstein}
Eric W. Weisstein.
Cistercian numerals.
\emph{MathWorld---A Wolfram Web Resource}.
\url{https://mathworld.wolfram.com/CistercianNumerals.html}.
Accessed 25 November 2026.

\bibitem{djokovic}
D.~\v{Z}. Djokovi\'c.
Distance-preserving subgraphs of hypercubes.
\emph{Journal of Combinatorial Theory, Series B}, 14(3):263--267, 1973.
\url{https://doi.org/10.1016/0095-8956(73)90010-5}.

\bibitem{savage}
Carla Savage.
A survey of combinatorial Gray codes.
\emph{SIAM Review}, 39(4):605--629, 1997.
\url{https://doi.org/10.1137/S0036144595295272}.

\bibitem{hardywright}
G.~H. Hardy and E.~M. Wright.
\emph{An Introduction to the Theory of Numbers}.
6th ed., revised by D.~R. Heath-Brown and J.~H. Silverman.
Oxford University Press, 2008.

\bibitem{knuth2}
D.~E. Knuth.
\emph{The Art of Computer Programming, Vol.~2:
Seminumerical Algorithms}.
3rd ed., Addison-Wesley, 1997.

\bibitem{knuth4a}
D.~E. Knuth.
\emph{The Art of Computer Programming, Vol.~4A:
Combinatorial Algorithms, Part~1}.
Addison-Wesley, 2011.

\bibitem{mutze}
Torsten M\"utze.
Combinatorial Gray codes---an updated survey.
\emph{The Electronic Journal of Combinatorics}, Dynamic Survey DS26, first published 2023, version of
20 September 2024.
\url{https://doi.org/10.37236/11023}.

\bibitem{iteris}
Patricio M. Vera.
Iteris Core v1.0, draft specification and reference implementation.
\url{https://github.com/patriciomvera/Iteris}, revision
\href{https://github.com/patriciomvera/Iteris/tree/65edae60e66ead237e6f260b7f447b20bba92528}{\texttt{65edae6}}.
\end{thebibliography}
\end{document}